\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[margin=26mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{hyperref}

\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\X}{\mathcal X}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\avsum}{\mathfrak S}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Hess}{\mathcal H}
\DeclareMathOperator{\tr}{tr}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Entangled singular integral forms]{Entangled singular integral forms associated with undirected graphs}

\author{Vjekoslav Kova\v{c}}
\address{University of Zagreb Faculty of Science, Department of Mathematics, Bijeni\v{c}ka cesta 30, 10000 Zagreb, Croatia}
\email{vjekovac@math.hr}

\date{December 23, 2026}

\begin{document}
\lefthyphenmin=3
\righthyphenmin=3

\begin{abstract}
We prove a continuous estimate in the open H\"older range for
multilinear forms with one variable per vertex and one function
per edge of a finite simple graph. We require cancellation in a set of variables that no single edge contains. The kernels can vary measurably with the center and scale. The theorem includes the twisted paraproduct and gives uniform bounds for sharp truncations of the triangular Hilbert transform throughout the full open H\"older range.
\end{abstract}

\maketitle

\tableofcontents

\section{Statements and examples}

The Oberwolfach report \cite{OWR} describes entangled multilinear
singular forms associated with finite simple undirected graphs.
Their dyadic variants appeared earlier in \cite{K,KT}.
Each variable is a vertex, and each function of two variables joins the corresponding
vertices by an edge. With a suitable kernel a path of length three
gives the twisted paraproduct \cite{Ktwist}. Joining its endpoints
gives the quadrilinear form studied
by Durcik \cite{Dur4,Dur}. A triangle, the simplest nonbipartite
example, gives the triangular Hilbert transform.
Durcik and Thiele placed such forms in the broader setting of singular Brascamp--Lieb estimates \cite{DTcube,DT}.

\begin{definition}[Graph data]\label{def:data}
Let $G=(V,E)$ be a finite simple undirected graph with at least two
edges and no isolated vertices. Fix an order on the ends of each
edge. Write $x_e=(x_i,x_j)$ for $e=ij$, and put
\[
             \mathcal F(x)=\prod_{e\in E}F_e(x_e).
\]
We select a set $P\subseteq V$ of vertices and require
\begin{equation}\label{eq:selection}
                    P\not\subseteq e\qquad(e\in E).
\end{equation}
In particular, two selected vertices suffice when they are
nonadjacent, and any three suffice. Throughout, the open
H\"older range means
\begin{equation}\label{eq:holder}
       1<p_e<\infty\quad(e\in E),\qquad
                  \sum_{e\in E}\frac1{p_e}=1 .
\end{equation}
\end{definition}

The inputs $F_e$ may be complex-valued measurable functions for
which the indicated norms are finite. The absolute value in the
estimate below is taken separately at each center and scale.
Equivalently, one can multiply the local forms by arbitrary
measurable coefficients of modulus at most one before integrating.
For the converse, choose the conjugate phase of the local form,
with value zero at its zeros.

Using Bellman functions, the author estimated dyadic paraproducts on bipartite
graphs in \cite{K} and suggested the triangle as a first example
beyond that class \cite[Section~6.2]{K}. In the bipartite case
\eqref{eq:selection} is precisely the cancellation condition of
the author and Thiele \cite[Sections~3.1--3.2]{KT}. Stip\v ci\'c
\cite{Stip} treated a related class of dyadic forms on hypergraphs.
The question of continuous estimates for bipartite graphs appears
in Durcik \cite[p.~1321]{Dur4} and in the author's work on point
configurations \cite[Section~6.1]{KA}. Our Theorem~\ref{th:continuous} also covers nonbipartite graphs and gives the entire range
\eqref{eq:holder}.

The translation-invariant multilinear singular integrals covered by
Theorem~\ref{th:continuous} are special cases of singular Brascamp--Lieb
forms \cite{DT}. For early examples see \cite{CM,LT1,LT2,MTT}.
Cubical, trilinear, and five-linear forms are studied in
\cite{DST,DTcube}, \cite{BDL,Lin}, and \cite{MZ}, respectively.

Thiele asked for the triangular Hilbert transform estimate at the
symmetric point $(3,3,3)$
\cite[Problem~13]{Problems}. The author, Thiele, and Zorin-Kranich
\cite{KTZ} studied its dyadic analogue. For cancellation estimates
for simplex forms see Zorin-Kranich \cite{ZK} and Durcik, the author,
and Thiele \cite{DKT}.
A related bilinear square function estimate was obtained in \cite{DKST}.
We use the singular value decompositions of
localized integral operators as in the proofs at the symmetric
point \cite{OT,OD,OV}. For a discussion of recent progress on
boundedness see Becker's talk \cite{Becker}. For an online exposition
of the proof at the symmetric point see \cite{Digest}. Roos's
Lean project \cite{Roos} gives an independent, AI-assisted
formalization of a streamlined proof of the nonmaximal estimate
at $(3,3,3)$. For off-diagonal estimates in the dyadic case, see
also Zorin-Kranich's contribution \cite{ZKlean} to that project.

Li, Liu, Wang, and Wu \cite{LLWW} proved the
uniform triangular estimate in the full open H\"older range and a maximal
estimate for input exponents $2<p,q<\infty$. Their argument uses
resolvents and averages of the inputs in each coordinate. The uniform estimate follows here from Theorem~\ref{th:continuous}.

\subsection{The main theorem}
Choose real linear forms $L_i$ on $\R^2$ such that
\begin{equation}\label{eq:transverse}
             \det(L_i,L_j)\ne0\qquad(ij\in E).
\end{equation}
For $z\in\R^2$ write $Lz=(L_i z)_{i\in V}$. Let $N=|V|$.

\begin{definition}[Admissible kernels]\label{def:admissible}
For $z\in\R^2$ and $T>0$ let $\varphi_{z,T}$ be a complex
Schwartz function on $\R^V$. Require that the evaluation
$(T,z,v)\mapsto\varphi_{z,T}(v)$ be measurable for the completion
of the product of Lebesgue measures on
$(0,\infty)\times\R^2\times\R^V$. For nonnegative integers $k,n$
put
\begin{equation*}
 S_{k,n}(\psi)=\sup_{v\in\R^V}|v|_\infty^k\|D^n\psi(v)\|_{\op}.
\end{equation*}
Use the real Fr\'echet derivative and the operator norm induced
by the maximum norm, with $D^0\psi=\psi$. Every such seminorm
of $\varphi_{z,T}$ must be bounded uniformly in $z,T$. At every
$z,T$ we require
\begin{equation}\label{eq:mean}
 \int_{\R}\varphi_{z,T}(v)\dd v_i=0
       \qquad(i\in P)
\end{equation}
for every fixed choice of all other coordinates.
\end{definition}

The kernels can be products of one-dimensional bumps. Neither
factorization nor parameter regularity beyond measurability is required.

\begin{theorem}[Continuous graph bound]\label{th:continuous}
Fix $G$, the forms $L_i$ satisfying \eqref{eq:transverse} and
the exponents in \eqref{eq:holder}. There exists an integer
$d\ge0$ such that for every $B_\varphi\ge0$ there is a finite
$C\ge0$ with the following property. For every $P$ satisfying
\eqref{eq:selection}, every admissible family with
\[
  \sup_{z\in\R^2,\ T>0}S_{k,n}(\varphi_{z,T})\le B_\varphi
       \qquad(0\le k,n\le d)
\]
and all $F_e\in \textup{L}^{p_e}(\R^2)$, one has
\begin{equation}\label{eq:cts}
 \int_0^\infty\int_{\R^2}
 \left|\int_{\R^V}\mathcal F(x)\,
   T^{-N}\varphi_{z,T}\big((x-Lz)/T\big)\dd x\right|
                     \dd z\,\frac{\dd T}T
 \ \le C\prod_{e\in E}\|F_e\|_{\textup{L}^{p_e}(\R^2)} .
\end{equation}
\end{theorem}

The inner integral converges absolutely for every $z,T$
(Section~\ref{sec:finish}). For a fixed kernel, dilating all inputs
by $\lambda$ multiplies the left side by $\lambda^2$ and the
right side by $\lambda^{2\sum_{e\in E}1/p_e}$. Thus the equality in
\eqref{eq:holder} is necessary for a nonzero bound.
Section~\ref{sec:sharp} discusses the other restrictions.

Taking $L_i z=z_1$ on one vertex class and $L_i z=z_2$ on the
other gives the bipartite case. On the complete graph on four
vertices we can use $z_1,z_2,z_1+z_2,z_1-z_2$ and select the first
three vertices. This gives a six-input estimate with cancellation at three vertices.

\begin{corollary}[Twisted paraproduct]\label{cor:twist}
Let $K$ be the inverse Fourier transform of a bounded multiplier $m$
that is smooth off the origin and satisfies the symbol estimates
$|\partial^\alpha m(\zeta)|\lesssim_\alpha|\zeta|^{-|\alpha|}$
for $\zeta\ne0$. Then
\[
 \left|\int_{\R^4} F(x+s,y)H(x,y)G(x,y+t)K(s,t)
                       \dd x\dd y\dd s\dd t\right|
 \lesssim \|F\|_{\textup{L}^p}\|G\|_{\textup{L}^q}\|H\|_{\textup{L}^r}
\]
for $1<p,q,r<\infty$ with $1/p+1/q+1/r=1$. All three norms
are on $\R^2$.
For Schwartz inputs the integral denotes the pairing of $K$
with the Schwartz function obtained by integrating the product
over $(x,y)\in\R^2$. The form extends by density.
\end{corollary}

\begin{proof}
Use coordinates $(x_1,x_2,y_1,y_2)$ with centers $(z_1,z_1,z_2,z_2)$.
Place $F,H,G$ on $x_2y_1,x_1y_1,x_1y_2$.
Writing $s=x_2-x_1$, $t=y_2-y_1$, integration of a kernel independent
of $z$ over $z\in\R^2$ gives a marginal with Fourier transform
$\widehat\varphi_T(-T\xi,T\xi,-T\eta,T\eta)$ in $(s,t)$.

Take a smooth radial bump supported in an annulus and of integral
one against $\dd r/r$ on $(0,\infty)$. Split it by an angular partition into two
functions $\chi_j(\zeta)$ supported where
$|\zeta_j|\ge c>0$, $j=1,2$. Take
\[
 \widehat\varphi_{j,T}(\xi_1,\xi_2,\eta_1,\eta_2)
 =\rho(\xi_1+\xi_2,\eta_1+\eta_2)\chi_j(\xi_2,\eta_2)
       m(\xi_2/T,\eta_2/T),
\]
where $\rho$ is smooth, supported in $|\zeta|<c$, and $\rho(0)=1$.
These are uniformly smooth on a common compact support by the
symbol bounds. For $j=1$ the multiplier vanishes when either
$\xi_i=0$, giving cancellation at the nonadjacent $x$ vertices.
For $j=2$ use the $y$ vertices. By \eqref{eq:cts} the form with multiplier
$m(\zeta)\sum_{j=1}^2\int_a^b\chi_j(T\zeta)\dd T/T$ is uniformly bounded
for $0<a<b<\infty$.
Let $a\downarrow0$, $b\uparrow\infty$ by dominated convergence
against the Fourier transform of the Schwartz test function.
\end{proof}
This is the trilinear form of the twisted paraproduct studied by
the author \cite{Ktwist}, a case of the two-dimensional bilinear
Hilbert transform of Demeter and
Thiele \cite{DeT}. See also \cite[formula~(3)]{OWR} and Bernicot's
Calder\'on--Zygmund decomposition along coordinate lines \cite{Ber}.
Related estimates concern Sobolev norms \cite{BK}, martingale
transforms \cite{KS}, and multiparameter multipliers \cite{BD}.
Durcik and Roos studied higher-dimensional analogues in \cite{DR}
and obtained the full open Banach range in their Lean project \cite{DRtw,DRtw2}.

\begin{corollary}[Triangular Hilbert transform]\label{cor:triangle}
For $1<p,q,r<\infty$ with $1/r=1/p+1/q$ one has
\[
 \sup_{0<\epsilon<R<\infty}
 \left\|\int_{\{v\in\R:\,\epsilon<|v|<R\}}F(x-v,y)G(x,y-v)\frac{\dd v}{v}\right\|_{\textup{L}^r(\R^2)}
 \lesssim_{p,q}\|F\|_{\textup{L}^p(\R^2)}\|G\|_{\textup{L}^q(\R^2)}.
\]
The integrals converge in $\textup{L}^r(\R^2)$ jointly as $\epsilon\downarrow0$
and $R\uparrow\infty$. The supremum is outside the norm.
\end{corollary}

\begin{proof}
Put $g_s(v)=(2\pi s)^{-1/2}e^{-v^2/(2s)}$, $h_s=\sqrt{s}\,g'_s$.
Use the triangle with centers $(z_1,z_2,-z_1-z_2)$ and kernel
$h_1^{\otimes3}$. Integrate over $z\in\R^2$ and $\epsilon<T<R$
before taking the absolute value. With $v=a+b+c$, integrating in
the centers convolves the three factors, giving $T^3g'''_{3T^2}(v)$.
Fubini is justified since on each slice $c=v-a-b$ the three edge
projections have unit absolute Jacobian, so
\[
 \int_{\R^2}|\mathcal F(a,b,v-a-b)|\dd a\dd b
 \le M:=\prod_{e\in E}\|F_e\|_{\textup{L}^{p_e}(\R^2)},
\]
and the convolution of the absolute values has bounded $\textup{L}^1(\R)$ norm.
For $v\ne0$, substitution gives
\[
 \int_R^\infty T^3g'''_{3T^2}(v)\frac{\dd T}T
 =\frac{g_3''(v/R)-g_3''(0)}{v}
 =-g_3''(0)\frac{\one_{\{|v|>R\}}}{v}+R^{-1}e(v/R),
\]
where $e\in \textup{L}^1(\R)$ by smoothness at zero and rapid decay at
infinity of $g_3''$. Subtract at the two endpoints. The errors
cost at most $2M\|e\|_{\textup{L}^1(\R)}$, so \eqref{eq:cts} bounds the sharply
truncated form with kernel $1/(a+b+c)$ by $O(M)$.

Take $F_{ab}=\overline H$, $F_{bc}(b,c)=F(-b-c,b)$ and
$F_{ac}(a,c)=G(a,-a-c)$. These changes preserve norms. Each fixed truncation belongs to
$\textup{L}^r(\R^2)$ by Minkowski and H\"older. In $(a,b,v)$ we obtain its uniform
bound by duality with $H\in \textup{L}^{r'}(\R^2)$.
For smooth compactly supported inputs the product has bounded support
in $(a,b,v)$. Subtracting its value at $v=0$ near zero by oddness
leaves a bounded integrand, giving joint norm convergence.
Density and the uniform bound give convergence in general.
\end{proof}

\subsection{Strategy}
The obstruction to summing in scale is already visible on a triangle.
A cancellation at a vertex acts on two edges at once. We regard
each edge locally as an operator, so that integrating at this
vertex amounts to multiplying two matrices with a sign-changing
factor between them. We will measure the size of that product
on each singular subspace. Removing the largest remaining singular
values on the three sides in turn then gives a summable series.

For unequal input sizes we need to gain the full area of the
smallest support, up to logarithms. We put this area into the
outer measure by changing the two measures at the ends of that edge.
The resulting kernel has bounded row and column integrals but can
be large pointwise. This explains the two energies below. A logarithmic
trace controls singular subspaces of bounded kernels. A resolvent
controls an entire product at a vertex even when it contains the
large kernel. The same integration by parts sums both energies.

Section~\ref{sec:local} sets up the local measures.
Sections~\ref{sec:matrix} and~\ref{sec:heat} prove the two vertex
estimates in Proposition~\ref{prop:tests}. Section~\ref{sec:graph}
assembles them into the graph bound for shifted Gaussians.
Section~\ref{sec:finish} passes to general kernels and inputs.

\section{Localizing at the smallest support}\label{sec:local}

We first take real step functions $|F_e|\le\one_{E_e}$ on finite
rectangular grids, zero off a compact box, with $E_e$ unions of
grid rectangles of positive area. Write
\[
 n_e=|E_e|,\quad n_0=\min_{e\in E} n_e,\quad n_*=\max_{e\in E} n_e,\quad
 \tau=\frac{n_0}{2n_*},\quad H=\log(2/\tau),\quad K=4/\tau^2 .
\]
Thus $H>1$ and $\log K=2H$. Identify each vertex with a compact
interval containing the relevant supports and subdivide it by all
incident grids. This loses nothing since there are no isolated
vertices. Write $\X_i$ for the finite set of cells at $i$ and
$\X_A=\prod_{i\in A}\X_i$ for $A\subseteq V$. For measures $\mu_i$
on the cells, put $\mu_A=\bigotimes_{i\in A}\mu_i$. The empty
product is a point of mass one. We abbreviate $\X_{\{i,j\}}$ to
$\X_{ij}$. Constants in $\lesssim$ in the Gaussian argument depend
only on $G,L$.

\begin{proposition}[Shifted Gaussians]\label{prop:gauss}
Suppose \eqref{eq:selection} and \eqref{eq:transverse} hold. For $\beta\ge1$
let $\dd\omega=\dd z\prod_{i\in V}g_\beta(u_i)\dd u_i$ on
$\R^2\times\R^V$, $p=Lz+tu$, and set
$\Psi^P(v)=\prod_{i\in P}h_1(v_i)\prod_{i\in V\setminus P}g_2(v_i)$.
Uniformly for $0<t_0<t_1<\infty$,
\begin{equation}\label{eq:goal}
 \int_{t_0}^{t_1}\int_{\R^2\times\R^V}
  \left|\int_{\R^V}\mathcal F(x)t^{-N}\Psi^P((x-p)/t)\dd x\right|
       \dd\omega\,\frac{\dd t}t
 \lesssim(1+\beta)^4 n_0 H^5 .
\end{equation}
\end{proposition}

The key feature is the first power of $n_0$. Since every $1/p_e$
is positive, the product $\prod_{e\in E} n_e^{1/p_e}$ exceeds $n_0$ by
at least a positive power of $n_*/n_0$, enough to absorb $H^5$.

\subsection{The change of measure}
Choose $e_0=ab$ with $n_{e_0}=n_0$ and put $U=F_{e_0}$.
We shall use Gaussians
\[
 \dd\nu_i=g_{\alpha_i t^2}(x_i-p_i)\dd x_i,\qquad
 \dd\bar\nu_i=G_t(x_i-p_i)\dd x_i,\qquad G_t=g_{4t^2},\qquad 1\le\alpha_i\le2 .
\]
We use the same symbols for these measures on $\R$ and for the
masses they assign to the cells in $\X_i$. Initially $\alpha_i=2$.
Since each input is constant on cell rectangles, a multiplier at
one vertex can be replaced by its average on each cell. For $i\in P$
let $D_i$ be the cell average against $\nu_i$ of
$h_{t^2}(x_i-p_i)/g_{2t^2}(x_i-p_i)$, a uniformly bounded ratio.
Elsewhere set $D_i=1$.

\begin{definition}[Weights]\label{def:weights}
For functions of scale and one or more centers use the supremum
$\mathcal M f(t,p)=\sup_{s\ge t,\ |q-p|_\infty\le s-t} f(s,q)$.
For $\{i,j\}=\{a,b\}$ put
\[
 \begin{aligned}
 w_i(t,x_i,p_j)&=\max\left\{\tau/2,\,
      \mathcal M\left(\int_{\R}|U(x_a,x_b)|G_s(x_j-q_j)\dd x_j\right)(t,p_j)\right\},\\
 m(t,p_a,p_b)&=\max\left\{\tau,\,
  \max_{i\in\{a,b\}}\mathcal M\left(\int_{\R}w_i(s,x_i,q_j)G_s(x_i-q_i)\dd x_i\right)
                    (t,p_a,p_b)\right\}.
 \end{aligned}
\]
The inner supremum for $w_i$ varies just one center, keeping $x_i$
fixed. Both centers vary for $m$. These averages are over all of
$\R$, with $U$ extended by zero. Thus $w_i=\tau/2$ outside the
chosen interval at $i$.
\end{definition}

The weights are at most one, with $w_i$ constant on cells in $x_i$.
Taking the point at the tip of each cone gives
\[
 \int_{\X_j}|U|\dd\bar\nu_j\le w_i,\qquad \int_{\X_i}w_i\dd\bar\nu_i\le m .
\]
Define
\[
 \gamma_i=\begin{cases}w_i/m&i=a,b,\\1&\text{otherwise},\end{cases}
 \quad \mu_i=\gamma_i\nu_i,\quad
 S=\frac{mU}{w_aw_b},\quad
 M_e=\begin{cases}S&e=e_0,\\F_e&e\ne e_0.\end{cases}
\]
The measures $\mu_i$ have bounded mass, $|S|\le K$, and
$\int_{\X_i}|S|\dd\mu_i\lesssim1$ for $i=a,b$, uniformly in the
other endpoint. Indeed, $\nu_i\lesssim\bar\nu_i$ and we have
$\int_{\X_i}\gamma_i\dd\bar\nu_i\le1$ and
$\int_{\X_i}|S|\gamma_i\dd\bar\nu_i=w_j^{-1}\int_{\X_i}|U|\dd\bar\nu_i\le1$
at either endpoint.
The identity $mS\dd\mu_a\dd\mu_b=U\dd\nu_a\dd\nu_b$ makes
the left side of \eqref{eq:goal} exactly
\begin{equation}\label{eq:local}
 \avsum\left|\int_{\X_V}\prod_{e\in E}M_e\prod_{i\in V}D_i\dd\mu_V\right|,
 \qquad
 \avsum f:=\int_{t_0}^{t_1}\int_{\R^2\times\R^V}m f\dd\omega\,\frac{\dd t}t .
\end{equation}
We use $\widetilde M_{e_0}=S/K$ and $\widetilde M_e=F_e$ otherwise
when pointwise bounds by one are needed.

\begin{lemma}[Size and variation]\label{lem:weights}
The weights are locally Lipschitz in time and centers. With gradients
in these variables, set
\[
 \begin{aligned}
 \mathcal D&=m-\tau+\sum_{i\in\{a,b\}}\int_{\X_i}(w_i-\tau/2)\dd\bar\nu_i,\\
 e&=\frac{t}{m}\left(|\nabla m|_1+
     \sum_{i\in\{a,b\}}\int_{\X_i}|\nabla w_i|_1\dd\bar\nu_i\right).
 \end{aligned}
\]
Then $e\lesssim1$ almost everywhere, and uniformly in $u$,
\begin{equation}\label{eq:budget}
 \sup_{t>0}\int_{\R^2}\mathcal D\dd z+
 \int_0^\infty\int_{\R^2}me\dd z\,\frac{\dd t}t
 \lesssim n_0H^2 .
\end{equation}
Moreover, for every edge $ij$ and every $t,u$,
\begin{equation}\label{eq:edge}
 \int_{\R^2}m\int_{\X_{ij}} |M_{ij}|\dd\mu_i\dd\mu_j\dd z\lesssim n_0 H^2 .
\end{equation}
\end{lemma}

\begin{proof}
For $v=w_i,m$ with respectively $d=1,2$ centers, nesting gives
$v(t+h,p+k)\le v(t,p)$ if $|k|_\infty\le h$. Conversely, increasing
a witnessing scale $s$ to $s+2h$ keeps its center admissible.
In the nested supremum for $m$ increase the inner scales by the
same $2h$, preserving the differences of scales. Each Gaussian
loses at most a factor $1+2h/t$ since $G_{s+2h}\ge sG_s/(s+2h)$.
Thus $v(t+h,p+k)\ge(1+2h/t)^{-d}v(t,p)$.
Comparing two points to a common later point gives local Lipschitz
continuity. At differentiability points
\[
                  |\nabla_p v|_1\le-\partial_t v\le 2d v/t .
\]
This proves the bound for $e$.

For $0\le f\le1$ integrable on the line, the supremum of
$(G_s*f)(q)$ over $|q-p|\le s$ is bounded by a constant times the
centered maximal function at $p$, by summing on dyadic annuli.
Its level sets above $\lambda$ thus have length $\lesssim\|f\|_{\textup{L}^1(\R)}/\lambda$
(select disjoint witnessing intervals whose triples cover each compact
subset). Integrating levels from $\tau/2$ to one first gives
\[
 \int_{\R^2}(w_i-\tau/2)\dd x_i\dd p_j\lesssim H n_0 .
\]
In the cone for $m$ we have $w_i(s,x_i,q_j)\le w_i(t,x_i,p_j)$.
Apply the same argument in $p_i$ to $f(x_i)=w_i(t,x_i,p_j)-\tau/2$,
then integrate over $p_j\in\R$. This bounds $\int_{\R^2}(m-\tau)\dd p_a\dd p_b$
by $O(H^2 n_0)$, since $m>\tau+\lambda$ requires
one of the two maximal averages of $f$ to exceed $\tau/2+\lambda$.

Change $z$ to $(p_a,p_b)$ by \eqref{eq:transverse}. In the terms
involving $w_i$, integration over $p_i\in\R$ removes $G_t$ exactly.
This proves the first bound of \eqref{eq:budget}. For the second,
bound each gradient by $-2\partial_t v$, integrate at fixed
centers over $0<t_0<t<t_1$ and use the same bounds at $t_0$.
Let $t_0\downarrow0$ and $t_1\uparrow\infty$.
Finally, on $e_0$ use the change-of-measure identity. Any other
edge meets at most one weighted vertex, so its local expression in
\eqref{eq:edge} is bounded by
$O(\mathcal D)+\tau\int_{\X_{ij}}\one_{E_{ij}}\dd\nu_i\dd\nu_j$.
Integration over $(p_i,p_j)\in\R^2$ costs $O(\tau n_{ij})=O(n_0)$ for the
last term.
\end{proof}

\section{Two matrix energies}\label{sec:matrix}

A \emph{star} at $r$ is a nonempty collection of edges incident to $r$.
Call $r$ the row and the other endpoints the columns $i$.
For example, with two arms $F_1,F_2$, integration at the row against
a signed factor $D_r$ gives the kernel
\[
 (F_1^*D_r F_2)(y_1,y_2)
   =\int_{\X_r}F_1(x,y_1)D_r(x)F_2(x,y_2)\dd\mu_r(x).
\]
Our two energies will give complementary information about this
product. One estimates its components along singular vectors,
the other its full Hilbert--Schmidt norm. We vary the measures by
$\dd\mu_i\mapsto(1+t_iD_i)\dd\mu_i$, including the row, where the $D_i$
are arbitrary real multipliers. For an energy $E$ write $A_i=\partial_i E$
and $Q_{ij}=\partial_i\partial_j E$ at zero, keeping all kernels fixed.
We seek a nonnegative row derivative $Q_{rr}$ and bounds for
mixed column derivatives in terms of individual edges. We use real $\textup{L}^2$ spaces with the given cell masses. Thus the
matrix entry of a kernel $F(x,y)$ in normalized cell indicators is
$F(x,y)\sqrt{\mu_r(x)\mu_i(y)}$. All masses are positive with bounded
total mass at each vertex.

\subsection{The trace energy}
For $0<\delta\le1$, $X\ge0$ and $V=V^*$ put $\ell=\log(2/\delta)$ and
\[
 \Phi_\delta(X)=\tr\big((X+\delta I)\log(I+X/\delta)-X\big),\qquad
 b_X^\delta(V)=\int_\delta^\infty
 \|(s+X)^{-1/2}V(s+X)^{-1/2}\|_{\HS}^2\dd s .
\]
Write $\Hess_\delta(J,D)=b_{J^*J}^\delta(J^*DJ)$.
The gradient and Hessian of $\Phi_\delta$ for the trace inner product are
$L=\log(I+X/\delta)$ and $b_X^\delta$. Indeed, differentiating
$L=\int_\delta^\infty(s^{-1}I-(s+X)^{-1})\dd s$ gives the integral of
$(s+X)^{-1}V(s+X)^{-1}$, locally dominated by $4s^{-2}\|V\|_{\op}$.
Hence $\tr((X+\delta I)L'[V])=\tr V$ by cyclicity, giving both formulas.

We shall use the Hessian to split a signed product into terms
carrying one of its original factors and a small remainder.
\begin{lemma}[Splitting a product]\label{lem:split}
For $X=FF^*$ one has
\begin{equation}\label{eq:lower}
 b_X^\delta(V)\ge\frac{\|V\|_{\HS}^2}{\delta+2\|X\|_{\op}},\qquad
 V=FT^*+TF^*+\sqrt\delta\,E,\quad
 2\|T\|_{\HS}^2+\|E\|_{\HS}^2\le b_X^\delta(V)
\end{equation}
for some $T,E$. In particular, for $J=[X\ Y]$ and $D=D^*$,
\begin{equation}\label{eq:split}
 X^*DY=X^*T+R^*Y+\sqrt\delta\,E,\qquad
 \|R\|_{\HS}^2+\|T\|_{\HS}^2+\|E\|_{\HS}^2\le\Hess_\delta(J,D).
\end{equation}
\end{lemma}
\begin{proof}
In an eigenbasis of $FF^*$ with eigenvalues $s_1,\dots,s_d$
counted with multiplicity, the coefficient
of $|V_{ij}|^2$ in $b$ is at least
$\int_\delta^\infty(s+s_i+s_j)^{-2}\dd s=(\delta+s_i+s_j)^{-1}$.
Put $W_{ij}=V_{ij}/(\delta+s_i+s_j)$. Then $T=WF$ and
$E=\sqrt\delta\,W$ work since their indicated cost is
$\sum_{1\le i,j\le d}(\delta+s_i+s_j)|W_{ij}|^2$. Apply this to $F=J^*$,
$V=J^*DJ$ and read the upper right block, writing $JW=[R\ T]$.
\end{proof}

Conversely, for $MM^*\le X$ and $\|X\|_{\op}\lesssim1$ we have
\begin{equation}\label{eq:hbound}
 b_X^\delta(MN^*+NM^*+\sqrt\delta\,E)
 \lesssim \ell\|N\|_{\HS}^2+\|E\|_{\HS}^2\qquad(E=E^*).
\end{equation}
Indeed, for $U=(s+X)^{-1/2}$ use $\|UM\|_{\op}^2\lesssim\min(1,s^{-1})$
and $\|U\|_{\op}^2\le s^{-1}$ in the defining integral.

Let $F_i(x,y_i)$ be the bounded arms $\widetilde M_{ri}$, so $|F_i|\le1$.
An ordinary arm may also be divided by $K$. Form one or two blocks
$M(x,y_I)=\prod_{i\in I}F_i(x,y_i)$ from a partition of the columns into
nonempty groups, with product column measures. Let $J$ be their
concatenation. Set
\[
 X_i=F_iF_i^*,\qquad V_i=F_iD_iF_i^*,\qquad B_i=b_{X_i}^\delta(V_i).
\]
\begin{lemma}[Derivatives for bounded arms]\label{lem:prod}
For $Y=JJ^*$ and $E=\Phi_\delta(Y)$ one has
$0\le E\lesssim\ell\|J\|_{\HS}^2$ and, for columns $i,j$,
\begin{equation}\label{eq:logrow}
 Q_{rr}=\Hess_\delta(J,D_r),\qquad 0\le Q_{ii}\lesssim\ell B_i,\qquad
 |Q_{ij}|\lesssim\ell\sqrt{B_iB_j}\quad(i\ne j).
\end{equation}
For a single edge $Q_{ii}=B_i$.
\end{lemma}
\begin{proof}
The size bound follows on eigenvalues since $\|J\|_{\HS}\lesssim1$.
For the row use $\Phi_\delta(Y)=\Phi_\delta(J^*J)$ and observe that
$J^*J$ changes by $t_rJ^*D_rJ$. For the columns each block contributes
to $Y$ the pointwise product $\prod_{i\in I}(X_i+t_iV_i)$
of integral kernels with respect to $\mu_r$.
Decompose $V_i=F_iT_i^*+T_iF_i^*+\sqrt\delta\,E_i$ by \eqref{eq:lower}.
Thus
\[
 Y_i:=\partial_iY=MN_i^*+N_iM^*+\sqrt\delta\,E'_i,\qquad
 \|N_i\|_{\HS}^2+\|E'_i\|_{\HS}^2\lesssim B_i ,
\]
where $N_i$ replaces $F_i$ in $M$ by $T_i$, and $E'_i$ multiplies $E_i$
pointwise by the remaining bounded Gram kernels. Now
$Q_{ii}=b_Y^\delta(Y_i)$, so \eqref{eq:hbound} applies. For $i\ne j$
the polarized Hessian contributes at most $\sqrt{Q_{ii}Q_{jj}}$.
It remains to estimate $\tr(LY_{ij})$, where $L=\log(I+Y/\delta)$
and $Y_{ij}=\partial_i\partial_jY$ vanishes for different blocks.

For later use we claim $|\tr(ZY_{ij})|\lesssim A\sqrt{B_iB_j}$ whenever
$Z=Z^*$ satisfies, in kernel notation,
\begin{equation}\label{eq:logest}
 \begin{aligned}
 &\|Z\|_{\op}+\sup_{x\in\X_r}\|(ZM)(x,\cdot)\|_{\textup{L}^2(\mu_I)}\\
 &\quad+\sqrt\delta\sup_{x\in\X_r}\|Z(x,\cdot)\|_{\textup{L}^2(\mu_r)}
       +\delta\|Z\|_{\textup{L}^\infty(\mu_r\otimes\mu_r)}\le A .
 \end{aligned}
\end{equation}
Indeed, expand the two factors $V_i,V_j$ of $Y_{ij}$ as above.
With $T_i,T_j$ on opposite sides we pair $Z$ with $N_iN_j^*$ or
its adjoint, using the first bound. For $T_i,T_j$ on the same side we pair $ZM$
with the product replacing both factors. Its row norm is at most
a constant times $a_i(x)a_j(x)$, where $a_i(x)=\|T_i(x,\cdot)\|_{\textup{L}^2(\mu_i)}$,
so the second bound and Cauchy--Schwarz in $x$ suffice.
With just one error $\sqrt\delta\,E_i$ the other factor is bounded
by a constant times $a_j(x)+a_j(x')$. Use Cauchy--Schwarz in $(x,x')$
and the third bound. With two errors use the last bound and
$\|E_i\|_{\HS}\|E_j\|_{\HS}$. This proves the claim.
For $Z=L$ one can take $A\lesssim\ell$. Indeed $\|L\|_{\op}\lesssim\ell$,
and
\[
 LMM^*L\le LYL\lesssim\ell^2Y,\qquad L^2\le4Y/\delta,\qquad
 0\le L\le Y/\delta .
\]
Take kernel diagonals, using $Y(x,x)\lesssim1$ and
$|L(x,x')|^2\le L(x,x)L(x',x')$.
\end{proof}

\subsection{The resolvent energy}
Scaling $S$ down by $K$ is too costly for the square of a full
star. Instead we keep one arm $T$ at full size, taking $T=S$ if present and
any ordinary arm otherwise. Number the columns $0,\dots,d-1$ with
$T$ at column $0$. Let $C$ be the product of the remaining arms (the constant $1$ on a unit column if
there are none), and put
\[
 X=TT^*,\qquad Y=CC^*,\qquad R=(I-\lambda X)^{-1},\qquad
 P=XR,\qquad E_\lambda=\tr(YP).
\]
Let $B\ge1$ bound both absolute marginal integrals of $T$ and the
masses. Take $0<\lambda\le\lambda_*=(4B^2)^{-1}$ and define the
$B_i$ as above with $F_0=T/K$ and $\delta=(2K)^{-4}$.

\begin{lemma}[Derivatives with one large arm]\label{lem:rare}
For the resolvent energy,
\begin{align}
 0\le E_\lambda&\lesssim\int_{\X_{r0}} |T|\dd\mu_r\dd\mu_0,\label{rare:size}\\
 Q_{rr}&\ge2\|T^*D_rRC\|_{\HS}^2,\qquad Q_{00}\ge0,\qquad
 Q_{jj}=0\quad(1\le j<d).\label{eq:rarerow}
\end{align}
For any $M\ge1$ the column derivatives satisfy
\begin{equation}\label{rare:column}
 M\sum_{0\le i<j<d}|Q_{ij}|\le Q_{00}+O\Big(M^2\lambda^{-1}\sum_{i=0}^{d-1}B_i\Big).
\end{equation}
\end{lemma}
\begin{proof}
Schur's test gives $\lambda X\le I/4$, so $X\le P\le4X/3$.
For \eqref{rare:size} bound $\|T^*C\|_{\HS}^2$ using $|C|\le1$
and $\int_{\X_r}|T(x,y)|\dd\mu_r(x)\le B$ for $y\in\X_0$. Furthermore the series
$P=\sum_{k=0}^\infty\lambda^k X^{k+1}$ gives bounded absolute marginals
and $\|P\|_{\textup{L}^\infty(\mu_r\otimes\mu_r)}\lesssim K$, since $X$ has absolute marginals
at most $B^2$ and kernel bounded by $BK$. Thus \eqref{eq:logest}
holds for $Z=P$, block $C$ and $A\lesssim1$, using
$\|P(x,\cdot)\|_{\textup{L}^2(\mu_r)}^2\lesssim K$.

For a row variation $H=I+tD_r$ the energy becomes
$\tr(YH P_t H)$ with $P_t=(I-\lambda XH)^{-1}X$, by inserting $H$
at every row integration in the series. At zero $P'_0=\lambda PD_rP$
and $P''_0=2\lambda^2PD_rPD_rP$. Hence, since $I+\lambda P=R$,
\[
 Q_{rr}=2\tr(YRD_rPD_rR)\ge2\|T^*D_rRC\|_{\HS}^2 .
\]
Column $0$ changes $X$ by $tU$ with $U=TD_0T^*$. Differentiating
$P=(R-I)/\lambda$ gives $P'=RUR=:J_0$ and
$P''=2\lambda J_0R^{-1}J_0$. Consequently
\[
 Q_{00}\ge\lambda\|J_0C\|_{\HS}^2,\qquad
 \delta\|J_0\|_{\HS}^2\lesssim K^{-4}\|U\|_{\HS}^2\lesssim B_0 ,
\]
the last step by \eqref{eq:lower} for $V_0=U/K^2$.
Each other column enters $Y$ affinely. For $0<i<j$ the claim
following \eqref{eq:logest} gives $|Q_{ij}|\lesssim\sqrt{B_iB_j}$.
The decomposition of $Y_j$ in Lemma~\ref{lem:prod} gives
\[
 |Q_{0j}|=|\tr(J_0Y_j)|\lesssim
 \sqrt{B_j}\big(\|J_0C\|_{\HS}+\sqrt{B_0}\big).
\]
Sum over $1\le j<d$ and absorb the first term by Young's inequality to get
\eqref{rare:column}.
\end{proof}

\section{Summing the vertex estimates}\label{sec:heat}

Write $I$ for the columns of a star at $r$.
Recall $\avsum$ from \eqref{eq:local} and put
$\mathcal B=(1+\beta)^4 n_0H^2$.

\begin{proposition}[Two estimates at a selected vertex]\label{prop:tests}
Let $r\in P$. With the original measures ($\alpha_i=2$) and
multipliers of Section~\ref{sec:local}, every star at $r$ satisfies
\begin{align}
 \avsum\Hess_\delta(J,D_r)&\lesssim\mathcal B\log^2(2/\delta)
       &&(0<\delta\le1),\label{eq:test1}\\
 \avsum\int_{\X_I}\left|\int_{\X_r}D_r\prod_{i\in I}M_{ri}\dd\mu_r\right|^2
                 \dd\mu_I
       &\lesssim\mathcal B H^3 .\label{eq:test2}
\end{align}
In \eqref{eq:test1} form $J$ from the normalized arms $\widetilde M_{ri}$
in any one or two blocks as in Lemma~\ref{lem:prod}.
\end{proposition}

The idea is to differentiate an energy in scale and trade the heat
derivatives for translations in $(z,u)$. We can choose a different
translation for each vertex. This freedom removes all mixed
derivatives involving the row.

\subsection{The cost of moving the weights}
Allow again $1\le\alpha_i\le2$. Vary the measures in the two energies
of Section~\ref{sec:matrix} in the directions given on each cell $A\in\X_i$ by
\[
 Z_i(A)\mu_i(A)=\gamma_i(A)t\partial_{p_i}\nu_i(A),\qquad
 Z_i(A)=\frac{1}{\nu_i(A)}\int_A\frac{x_i-p_i}{\alpha_i t}\dd\nu_i(x_i).
\]
Thus $A_i,Q_{ij}$ now use $Z_i$ in place of $D_i$. Jensen's
inequality and Gaussian decay give
$(1+Z_i^2)\nu_i\lesssim\bar\nu_i$ on cells. In particular all
mass and absolute marginal bounds used for $T$ in the resolvent
energy hold with this extra factor in the integrated variable.
Choose $B$ large enough to include these bounds.

\begin{lemma}[Moving the weights]\label{lem:motion}
Let $\partial$ differentiate only the weights $w_a,w_b,m$, including
their occurrences in $\mu_i$ and $S$, in a direction of maximum
norm at most $t$ in $(t,p_a,p_b)$. In particular $Z_i$ stays fixed.
For either energy, with
$\ell=1$ in the resolvent case, almost everywhere
\[
 |\partial(mE)|\lesssim m\ell e,\qquad
 |\partial(mA_i)|\lesssim m(\ell e+\sqrt{\ell e Q_{ii}}).
\]
Also $\int_{\R^2}m E\dd z\lesssim \ell n_0H^2$ at every $t,u$.
\end{lemma}

\begin{proof}
The last assertion follows from \eqref{eq:edge}, Lemma~\ref{lem:prod}
and \eqref{rare:size}. For a bounded product keep just one factor
in its squared norm, using $|\widetilde M_f|^2\le |M_f|$ and bounded
masses. Use dots for $\partial$ and put $d_m=|\dot m|/m$, $d_j=|\dot w_j|/w_j$ for $j=a,b$
and $d_j=0$ elsewhere. These quantities are bounded, and
\begin{equation}\label{eq:speed}
 d_m+\sum_{j\in\{a,b\}}\int_{\X_j} d_j(1+Z_j^2)\dd\mu_j\lesssim e
\end{equation}
since $\gamma_j=w_j/m$ at the two endpoints.

For the resolvent expand $E_\lambda=\sum_{k=1}^\infty\lambda^{k-1}
\tr(CC^*(TT^*)^k)$. Each trace integrates a path of $2k$ factors
$T$ with the two end rows attached to copies of $C$ sharing the
same tuple of ordinary columns. Its domain is
$\X_r^{k+1}\times\X_0^k\times\X_{I\setminus\{0\}}$ with the
corresponding product measure. A measure derivative inserts $Z_i$
at each occurrence of variable $i$ in turn. A weight derivative
costs a bounded multiple of $d_m$ or one $d_j$ at a vertex of the
path or in the tuple. Bound $|C|$ by one. Starting at the free
ends, integrate along the path towards the differentiated vertex
by the absolute marginal estimates, with $|Z_i|$ included when
present. At the last variable use \eqref{eq:speed}. If the weight
derivative is in the tuple, integrate the whole path and use
\eqref{eq:speed} in the tuple instead. This bounds either derivative
of the $k$th term, including $m$, by
$O(k^2\lambda^{k-1}B^{2k}me)$. The series converges since
$\lambda B^2\le1/4$. Termwise differentiation is valid also
locally in the finite matrices by the strict spectral bound.

For the trace energy use normalized cell indicators, and put
$N=\dot J$, $P_0=\log(I+JJ^*/\delta)J=J\log(I+J^*J/\delta)$.
In kernel notation each entry of $N$ is bounded by a constant
times $d_m$ plus the $d_j$ of its variables, by differentiating
the square roots of masses and the kernel. Thus
$\|N\|_{\HS}^2\lesssim e$. Rows and columns of $P_0$ have $\textup{L}^2$ norms $O(\ell)$
by taking kernel diagonals in $P_0P_0^*\lesssim\ell^2JJ^*$ and
$P_0^*P_0\lesssim\ell^2J^*J$.
Consequently
\[
 |\langle P_0,N\rangle_{\HS}|+
 |\langle P_0,Z_i N\rangle_{\HS}|\lesssim\ell e ,
\]
where $Z_i N$ multiplies the kernel on blocks containing $i$ and
is zero elsewhere. Indeed, for a term with $d_j$ fix that variable,
apply Cauchy--Schwarz in all others and use \eqref{eq:speed} last.
If $i=j$ retain $|Z_j|$ in that last integral. The same pairings
with $J$ instead of $N$ are $O(\ell)$.

Now $\dot E=2\langle P_0,N\rangle_{\HS}$. Use
$(G,V)=(J^*J,J^*Z_iJ)$ at the row and $(JJ^*,JZ_iJ^*)$ at a column,
extending $Z_i$ by zero on the other block. Then
$A_i=\tr(\log(I+G/\delta)V)=\langle P_0,Z_iJ\rangle_{\HS}$.
Differentiation gives
\[
 \dot A_i=b_G^\delta(\dot G,V)+2\langle P_0,Z_iN\rangle_{\HS},
\]
using polarization. By \eqref{eq:hbound},
$b_G^\delta(\dot G)\lesssim\ell\|N\|_{\HS}^2$, and
$b_G^\delta(V)=Q_{ii}$. Cauchy--Schwarz finishes the proof.
\end{proof}

\subsection{Integration by parts}
Let $\mathcal A=\{r\}\cup I$. For $i\in\mathcal A$ set
\[
 \mathcal L_i=t v_i\cdot\nabla_z-\beta\partial_{u_i},\qquad
 c_{ij}=L_jv_i-\beta\one_{\{i=j\}} .
\]
Choose $v_r$ parallel to $L_r^{\mathsf T}$ with $L_rv_r=\alpha_r+\beta$.
For each column solve $L_iv_i=\alpha_i+\beta$, $L_rv_i=-L_iv_r$.
Thus $c_{ii}=\alpha_i$, $c_{ri}+c_{ir}=0$ for columns, and
$|c_{ij}|\lesssim1+\beta$ by transversality.

\begin{lemma}[Heat estimate]\label{lem:heat}
For either energy and any ordering of the columns,
\begin{equation}\label{eq:heat}
 \avsum\left(\tfrac12\sum_{i\in\mathcal A}Q_{ii}
 +\sum_{\substack{i,j\in I\\i<j}}(c_{ij}+c_{ji})Q_{ij}\right)
 \lesssim(1+\beta)^2\ell n_0H^2 .
\end{equation}
\end{lemma}

\begin{proof}
Write $P_i$ for the first variation in $\gamma_i t^2\partial_{p_i}^2\nu_i$.
Since $t\partial_t\nu_i=\alpha_i t^2\partial_{p_i}^2\nu_i$ at
fixed center and $\mathcal L_i p_j=tc_{ij}$, the chain rule gives
\[
 \begin{aligned}
 t\partial_t(mE)&=R_0+m\sum_{i\in\mathcal A}(\alpha_iP_i+u_i A_i),\\
 \mathcal L_i(mA_i)&=R'_i+m\left(\alpha_iP_i+
                       \sum_{j\in\mathcal A}c_{ij}Q_{ij}\right).
 \end{aligned}
\]
Here $R_0,R'_i$ differentiate only the weights. The second $P_i$
comes from differentiating the signed direction $Z_i\mu_i$.
The Gaussian density in $\omega$ has logarithmic derivative $u_i$
under $\mathcal L_i$. Thus
\[
 \int_{\R^2\times\R^V}\big(\mathcal L_i(mA_i)+u_i mA_i\big)\dd\omega=0
 \qquad(i\in\mathcal A).
\]
Sum over $i\in\mathcal A$ and subtract the integrated time identity.
The $P_i$, the $u_i A_i$ and all mixed row terms cancel.

Integration over $t_0<t<t_1$ against $\dd t/t$ leaves the difference of the two boundary
energies, bounded by Lemma~\ref{lem:motion}, and the errors
$R_0-\sum_{i\in\mathcal A} R_i'$. The weight velocities divided by $t$ are
$(1,u_a,u_b)$ and $(0,c_{ia},c_{ib})$, respectively. By the same
lemma and Young's inequality,
\[
 |R_0|\lesssim(1+|u|)m\ell e,\qquad
 |R'_i|\le \tfrac12 mQ_{ii}+O((1+\beta)^2m\ell e).
\]
Apply \eqref{eq:budget} and average over $u\in\R^V$ with density
$\prod_{i\in V}g_\beta(u_i)$, whose first absolute moment is $O(\sqrt\beta)$. Since $\alpha_i\ge1$, this proves
\eqref{eq:heat}.

For justification, the functions differentiated are locally
Lipschitz. Null sets for the weights pull back to null sets by
the invertible change $z\mapsto(p_a,p_b)$. On a fixed grid and
scale interval the Gaussian masses of bounded cells decay like
$O(e^{-c p_i^2})$ and their relative derivatives grow at most
polynomially in $p,u$. Each block contains a row and a neighboring
column. In the resolvent use $T$ and $T^*C$ as arguments, since
$E_\lambda=\tr((T^*C)^*(I-\lambda T^*T)^{-1}T^*C)$.
Thus the energies and required derivatives are bounded by a
polynomial times $\sum_{j\in I}e^{-c(p_r^2+p_j^2)}$, by smoothness
of the matrix functions on the compact ranges in question.
This is integrable against $\omega$ by \eqref{eq:transverse}.
Fubini and integration by parts with cutoffs therefore apply.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tests}]
For a single bounded arm there are no mixed column terms. Hence
\eqref{eq:heat} gives
\[
 \avsum (Q_{rr}+B_i)\lesssim(1+\beta)^2\ell n_0H^2 .
\]
For a bounded product use \eqref{eq:logrow} to charge all mixed
terms to $O((1+\beta)\ell\sum_{i\in I}B_i)$. For the resolvent use
Lemma~\ref{lem:rare}, specifically \eqref{rare:column}, with $M$ a sufficiently large multiple of
$1+\beta$ to absorb half of $Q_{00}$, charging the rest to
$O((1+\beta)^2\lambda^{-1}\sum_{i\in I}B_i)$ at $\delta=(2K)^{-4}$.
Using the single-arm estimate with the same variances we obtain
\begin{equation}\label{eq:row}
 \avsum Q_{rr}\lesssim
 \begin{cases}
  \mathcal B\ell^2&\text{for the trace},\\
  \mathcal B H/\lambda&\text{for the resolvent}.
 \end{cases}
\end{equation}

Take $\alpha_r=1$ and all other variances $2$, denoting the changed
objects by a tilde. Then
$D_r\mu_r=-\widetilde Z_r\widetilde\mu_r$ and
$\widetilde\mu_r\le\sqrt2\,\mu_r$. Thus the signed Gram matrix
changes only by a sign and $\widetilde J^*\widetilde J\le\sqrt2 J^*J$.
Consequently
$\Hess_\delta(J,D_r)\le2\Hess_\delta(\widetilde J,\widetilde Z_r)$.
Indeed for each $s$ the inverse $A=(s+J^*J)^{-1}$ is at most
$\sqrt2$ times the corresponding $\widetilde A$, so the two
factors $A^{1/2}\widetilde A^{-1/2}$ and its adjoint cost at most
$2^{1/4}$ each before squaring. This proves \eqref{eq:test1}.

For \eqref{eq:test2} work entirely at the changed variances and
suppress tildes. The identity of signed measures makes the square
to estimate exactly $\|T^*Z_r C\|_{\HS}^2$. We need the resolvent
estimate at $\lambda=0$, where the bound in \eqref{eq:row} blows up.
To reach this endpoint we truncate the series and differentiate
a polynomial.
We know from \eqref{eq:rarerow} and \eqref{eq:row} that
$\avsum\lambda\|T^*Z_r R C\|_{\HS}^2\lesssim\mathcal B H$.
Replace $R$ by $R_n=\sum_{k=0}^n(\lambda X)^k$ with
$n=\lceil\log_2(2K)\rceil$. Uniformly for $0\le\lambda\le\lambda_*$,
\[
 \|T^*Z_r(R-R_n) C\|_{\HS}
 \lesssim4^{-n}\|T^*Z_r T\|_{\HS}
 \le\|(T/K)^*Z_r(T/K)\|_{\HS},
\]
by factoring $R-R_n=\lambda TT^*(\lambda X)^nR$.
By \eqref{eq:lower} and the single-arm estimate, the square of the
last norm has integral $\lesssim\mathcal B H$ at $\delta=(2K)^{-4}$.
Therefore the polynomial
$q(\lambda)=\lambda\avsum\|T^*Z_r R_n C\|_{\HS}^2$ of degree at
most $d=2n+1$ is bounded by $O(\mathcal B H)$ on $[0,\lambda_*]$.
Its coefficients are integrable before taking $\avsum$, as is
seen by interpolating at $d+1$ positive points of this interval.

Finally $|q'(0)|\le 2d^2\sup_{0\le\lambda\le\lambda_*}|q(\lambda)|/\lambda_*$. Indeed, rescale to
$[-1,1]$ with the endpoint at $1$ and interpolate at $\cos(j\pi/d)$,
$0\le j\le d$. The derivatives at $1$ of the Lagrange basis functions
have signs $(-1)^j$ by their product formulas. Their absolute sum is
therefore the derivative at $1$ of the polynomial
$\cos(d\arccos x)$, namely $d^2$. Since $q'(0)$ is the required
integral and $d\lesssim H$, this proves \eqref{eq:test2}.
\end{proof}

\section{From stars to graphs}\label{sec:graph}

We now prove Proposition~\ref{prop:gauss} using \eqref{eq:local}. The selection condition leaves two cases.
Two nonadjacent selected vertices give separate integrals that can be
squared directly. On a selected triangle, the vertices share edges,
so we first separate the two incident sides at a vertex by
\eqref{eq:split}.

Write $e_0$ for the exceptional edge and reserve $a,b,c$ for the triangle.
Locally we denote a vertex and its variable by the same letter.
Write $\|\cdot\|$ for the operator norm and $\|\cdot\|_{\HS}$ for
the Hilbert--Schmidt norm. Put $N(r)=\{i\in V:ri\in E\}$. For each
$r\in P$ let $\mathcal J_r$ be the family of matrices from
Proposition~\ref{prop:tests} indexed by a nonempty subset of $N(r)$
or an ordered pair of disjoint nonempty subsets of $N(r)$. Thus
\[
 \mathcal E_\delta=\sum_{r\in P}\sum_{J\in\mathcal J_r}\Hess_\delta(J,D_r),
 \qquad
 \avsum\mathcal E_\delta\lesssim\mathcal B\log^2(2/\delta).
\]

\begin{lemma}[Slicing the two blocks]\label{lem:slices}
At a selected vertex take two blocks of Proposition~\ref{prop:tests} of the form
$X=F(x,y)U_1(x,h_1)$, $Y=G(x,z)U_2(x,h_2)$, where the $U_i$ are
products of bounded edge factors. Let $O_1,O_2$ be disjoint sets
of vertices indexing $h_1,h_2$, separate from $x,y,z$ and possibly
including unused variables. Put $O=O_1\cup O_2$ and
$h=(h_1,h_2)\in\X_O$. Suppose $0\le w(h)\le K$ and
$\int_{\X_{O_j}}w(h)\dd\mu_{O_j}(h_j)\lesssim1$ for $j=1,2$,
uniformly in the other group. Then, with
$D'=D U_1 U_2$ acting by multiplication at the vertex,
\begin{equation}\label{eq:slices}
 \begin{aligned}
 &\int_{\X_O} w(h)\|L F^*D'G N\|_{\HS}^2\dd\mu_O(h)\\
 &\qquad\lesssim
 \big(\|LF^*\|^2\|N\|^2+\|L\|^2\|GN\|^2+
 K\delta\|L\|^2\|N\|^2\big)\mathcal E_\delta
 \end{aligned}
\end{equation}
for any fixed operators $L,N$ of the indicated sizes.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:split} before adding unused variables, then
extend all kernels constantly in them. This costs bounded factors in
the squared norms. Fixing the outside variables $h_1,h_2$ gives
\[
 F^*D'G=F^*U_1 T_{h_2}+R_{h_1}^* U_2 G+\sqrt\delta\,E_h,\qquad
 \|T\|_{\HS}^2+\|R\|_{\HS}^2+\|E\|_{\HS}^2\lesssim\mathcal E_\delta .
\]
After multiplication by $L,N$ the first term has norm at most
$\|LF^*\|\|T_{h_2}\|_{\HS}\|N\|$. Integrate its square against $w$
over $h_1\in\X_{O_1}$ first. Reverse the roles for the second and use $w\le K$
for the last.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gauss}]
For the full star at a selected vertex $r$, take $w=1$ or, when
$r\notin e_0$, $w=|S|$. Set $I_1=\varnothing$, $I_{|S|}=e_0$
and $J_r(w)=N(r)\cup I_w$. Define
\[
 H_r(w)=\int_{\X_{J_r(w)}} w
       \left|\int_{\X_r}D_r\prod_{i\in N(r)}M_{ri}\dd\mu_r\right|^2
       \dd\mu_{J_r(w)} .
\]
We have $\avsum H_r(w)\lesssim\mathcal B H^3$ for $w=1$
by \eqref{eq:test2}. The same estimate holds for $w=|S|$ if $e_0$
misses $r$. Indeed, if an endpoint
is absent from the star, integrate it out by the marginal bound.
Otherwise separate the endpoints between two groups and use
\eqref{eq:slices} with $F=G=1$ on one-point column spaces of mass one,
$L=N=I$ and $\delta=K^{-3}$. Both marginals are bounded by the
Schur bounds and $\log K=2H$.

If selected vertices $r,s$ are nonadjacent, integrate over $\X_{rs}$ first.
The two row integrals have absolute product at most half the sum
of their squares. The remaining factors are bounded by a constant
times $w$, taking $w=|S|$ precisely when $e_0$ misses both vertices.
Thus the two star estimates suffice. Otherwise the selected vertices
form a clique containing a triangle $a,b,c$ by the selection condition.

\subsection{Cutting the three sides}
Put $O=V\setminus\{a,b,c\}$ and write $h\in\X_O$ for the outside
variables. The local integral takes the form
\[
 \int_{\X_V}W(h)D'_a D'_b D'_c\, A(b,a) B(b,c) C(a,c)
                  \dd\mu_V(a,b,c,h),
\]
where $D'_r=D_r U_r$ includes all edges from $r$ to the outside,
and $W$ collects the remaining factors. First use the bounded
$\widetilde M_e$ on every edge meeting the triangle. Thus
$|W|\lesssim w(h)$, where $w=|S|$ if $e_0$ lies outside and $w=1$
otherwise. In the first case separate its endpoints between
$h_1,h_2$. In either case \eqref{eq:slices} applies at each vertex
with one triangle side in each block, distributing the factors of
$U_r$ according to this partition.

Let $\mathcal T(\sigma)$ denote this integral with all three sides
restricted to singular values at most $\sigma$. Fix $M\ge1$ bounding
the operator norms of every original edge, possible by the mass
and Schur bounds. Put $\sigma_0=M$ if $e_0$ lies outside, $\sigma_0=M/K$
otherwise. We claim
\begin{equation}\label{eq:graph-cut}
            \avsum|\mathcal T(\sigma_0)|\lesssim \sigma_0\mathcal B H^2 .
\end{equation}
At $\sigma=2^{-j}\sigma_0$, $j\ge0$, lower the cutoffs to $\sigma/2$ one by one.
Relabel so that $C$ changes. List its positive singular values
$s_1,\ldots,s_{\operatorname{rank}C}$ with multiplicity and put
\[
 I_\sigma=\{i\in\{1,\ldots,\operatorname{rank}C\}:
                  \sigma/2<s_i\le\sigma\}.
\]
The removed part is $\sum_{i\in I_\sigma}s_i u_i\otimes v_i$.
For the current cuts
$A_0,B_0$ set $P_i=A_0D'_a u_i$, $Q_i=B_0D'_c v_i$.
Integrating over $\X_{ac}$ leaves $\sum_{i\in I_\sigma} s_i P_i Q_i$ against $W D'_b$,
so the change is bounded by
\[
             C_G \sigma\int_{\X_O} w(h)\sum_{i\in I_\sigma}(\|P_i\|_{\textup{L}^2(\mu_b)}^2+\|Q_i\|_{\textup{L}^2(\mu_b)}^2)\dd\mu_O(h) .
\]
To bound the first sum take $L=\sum_{i\in I_\sigma} s_i^{-1}u_i\otimes v_i$
and $N$ the projection with $A_0^*=A^*N$. Then
\[
 \sum_{i\in I_\sigma}\|P_i\|_{\textup{L}^2(\mu_b)}^2=\|LC^*D'_a A^*N\|_{\HS}^2,\qquad
 \|LC^*\|\le1,\quad \|L\|\le2/\sigma,\quad \|A^*N\|\le \sigma .
\]
Use \eqref{eq:slices} at $a$ with $\delta_j=4^{-j}K^{-3}$, so
$K\delta_j\le \sigma^2$. Transposing $C$ gives the same estimate at $c$.
Hence the three changes together cost $\lesssim \sigma\mathcal E_{\delta_j}$.
At each fixed center, shift and scale, the three matrices
eventually vanish under the cuts. Telescoping and using
$\sum_{j=0}^\infty2^{-j}(H+j)^2\lesssim H^2$ gives \eqref{eq:graph-cut}. The cuts
are measurable by finite-dimensional Borel functional calculus,
and only uncut Hessians enter the majorant. This proves the
desired bound when $e_0$ lies outside.

\subsection{Restoring the exceptional edge}
Suppose $e_0$ meets the triangle. We must multiply the bounded
form by $K$ to undo the normalization. The factor $\sigma_0=M/K$
in \eqref{eq:graph-cut} pays for this on the small singular values.
For the larger ones we use the full star estimate \eqref{eq:test2}.

Relabel so $a$ lies on $e_0$ and $b$ does not. Return to the original
kernels. Either $C=S$ or $U_a$ contains $S(a,k)$ for an outside
vertex $k$. Set $w=1$ in the first case and $w=|S(a,k)|$ in the
second. Thus $|D'_a|\lesssim w$, $\int_{\X_O}w\dd\mu_O(h)\lesssim1$ and
$U_b,U_c,W$ are bounded. Put $\eta=M/K$, $\delta=K^{-3}$.

We first cut $A,B$ at $\eta$. At $b$ write $Y=B U_b$ and pair
$A^*D_bY$ with the kernel $Q(a,c,h)=W D'_a C D'_c$. For fixed $h$
write $Q_h=Q(\cdot,\cdot,h)$. Put
$\Lambda=\X_{ab}\times\X_O$ and
$\dd\rho=\dd\mu_a(a)\dd\mu_b(b)\dd\mu_O(h)$.
Directly from the two stars,
\[
 \int_{\X_O}\|A Q_h\|_{\HS}^2\dd\mu_O(h)\lesssim H_a(1),\qquad
 \int_{\Lambda}|(Q_h B^*)(a,b)|^2\,w^{-1}\dd\rho\lesssim H_c(w).
\]
Indeed the integral over $\X_a$ in $A Q_h$ contains the full star at $a$,
and in the second $|D'_a|^2/w\lesssim w$, taking $0/0=0$.

The discarded part pairs $Q_h$ with two blocks
$P(A^*D_bY_h)N$, where $Y_h=U_b(\cdot,h)B$ and
\[
             (P,N)=(P_{>\eta},I)\quad\text{or}\quad
                    (P_{\le\eta},N_{>\eta}).
\]
Here $P,N$ project onto right singular vectors of $A,B$ respectively.
For the corresponding left projections we have $AP=P'A$, $BN=N'B$. As in Lemma~\ref{lem:slices} split
\[
             A^*D_bY_h=A^*T_h+R^*U_b B+\sqrt\delta\,E_h .
\]
The first term pairs $T_h$ with $APQ_hN=P'AQ_hN$, giving a bound
$\lesssim\|T\|_{\HS} H_a(1)^{1/2}$. For the second, Cauchy--Schwarz in
$a,b,h$ gives
\[
 \begin{aligned}
 &\left(\int_{\Lambda}w|(RP)(b,a)U_b(b,h)|^2\dd\rho\right)^{1/2}
 \left(\int_{\Lambda}|(Q_h B^* N')(a,b)|^2 w^{-1}\dd\rho\right)^{1/2}\\
 &\qquad\lesssim\|R\|_{\HS} H_c(w)^{1/2},
 \end{aligned}
\]
since $\int_{\X_O}w\dd\mu_O(h)\lesssim1$ and $N'$ contracts in $b$ at fixed
$a,h$, where $w$ is constant. For the error at
least one projection is above $\eta$, whence
\[
 \begin{aligned}
 \eta^2\int_{\X_O}\|P Q_h N\|_{\HS}^2\dd\mu_O(h)
 &\le\int_{\X_O}(\|A Q_h\|_{\HS}^2+\|Q_h B^*\|_{\HS}^2)\dd\mu_O(h)\\
 &\lesssim H_a(1)+K H_c(w).
 \end{aligned}
\]
As $K\delta\le\eta^2$, Cauchy--Schwarz bounds the total cost by
a constant times $\mathcal E_\delta+H_a(1)+H_c(w)$.

If $C=S$ what remains is $K\mathcal T(\eta)$ since $\|S/K\|\le\eta$.
Otherwise put $I_{>\eta}=\{i\in\{1,\ldots,\operatorname{rank}C\}:s_i>\eta\}$
and remove these modes of $C$ using $P_i,Q_i$
as above with the original $D'_a$. Assign the entire singular
value to the endpoint $a$, bounding the discarded part by a constant times
\[
            \int_{\X_O}\sum_{i\in I_{>\eta}}
            (s_i^2\|P_i\|_{\textup{L}^2(\mu_b)}^2+\|Q_i\|_{\textup{L}^2(\mu_b)}^2)\dd\mu_O(h) .
\]
The first sum equals $\|A_0 D'_a C_{>\eta}\|_{\HS}^2\le
\|A D'_a C\|_{\HS}^2$ since both cuts act by projections on the outer
variables. This gives $\lesssim H_a(1)$ after integration over $\X_O$ against $\mu_O$. For the second apply
\eqref{eq:slices} at $c$ with weight one as before, now with
$\|L\|\le1/\eta$ and $\|B_0\|\le\eta$. This gives a bound
$\lesssim\mathcal E_\delta$. Again $K\mathcal T(\eta)$ remains.
By \eqref{eq:graph-cut} and the star estimates the overall bound is
$\lesssim\mathcal B H^3$, as required.
\end{proof}

\section{General kernels and interpolation}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{th:continuous}]
Write $f_{[t]}(x)=t^{-N}f(x/t)$ and let $\mathcal T(F)(T,z)$ be
the inner integral in \eqref{eq:cts}. We first record that
\[
 \begin{aligned}
 \mathcal T(F)(T,z)&=\int_{\R^V}\mathcal F(Lz+Tv)\varphi_{z,T}(v)\dd v,\\
 |\mathcal T(F)(T,z)|&\lesssim B_\varphi T^{-2}\prod_{e\in E}\|F_e\|_{\textup{L}^{p_e}(\R^2)}.
 \end{aligned}
\]
Indeed, taking $d\ge 2N$, we can majorize the kernel here by
$C B_\varphi\prod_{i\in V}(1+|v_i|)^{-2}$. Apply H\"older with this product
weight. In the $p_e$th power integral only the two coordinates of $e$
matter, and changing variables there costs $T^{-2}$.
This proves absolute convergence and continuity in the inputs at
every $(T,z)$. It also allows us to use Borel representatives of
the inputs, since coordinate projections pull null sets back to
null sets. The integrand in $v$ is then jointly measurable for
the completed product measure. By Fubini on compact parameter
sets, $\mathcal T(F)$ is
Lebesgue measurable in $(T,z)$. Write $\dd\lambda=(\dd T/T)\dd z$
on $(0,\infty)\times\R^2$. Tonelli identifies
$\|\mathcal T(F)\|_{\textup{L}^1(\lambda)}$ with the left side of \eqref{eq:cts},
where the center integral is defined for almost every $T$.

\smallskip
\noindent\emph{Expansion in shifted Gaussians.}
Fix $z,T$ and put $\varphi=\varphi_{z,T}$. With Fourier phase
$-2\pi\mathrm i x\cdot\xi$, write
\[
 q(\xi)=\prod_{i\in P}2\pi\mathrm i\xi_i,\qquad
 \widehat\varphi=q\psi,\qquad
 \widehat{\Psi^P}=q e^{-\Omega},\qquad
 \Omega(\xi)=2\pi^2\Big(\sum_{i\in P}\xi_i^2+2\sum_{i\in V\setminus P}\xi_i^2\Big).
\]
Here $\psi$ depends continuously on $\varphi$ in Schwartz space.
Indeed, \eqref{eq:mean} gives vanishing on each hyperplane
$\xi_i=0$ for $i\in P$. To divide by $\xi_i$ on $|\xi_i|\le1$ use
$\int_0^1\partial_i\widehat\varphi(\ldots,s\xi_i,\ldots)\dd s$,
and elsewhere differentiate the quotient directly. This controls
each Schwartz seminorm by finitely many others and preserves vanishing
on the remaining hyperplanes, so we may repeat the division.

Take a smooth compactly supported cutoff $\chi$ equal to one near zero.
Put $\chi_0=\chi$, $\chi_j=\chi-\chi(2\cdot)$ for $j\ge1$, and set
\[
 t_j=2^{-j}T,\qquad
 \widehat c_j(\xi)=\chi_j(\xi)e^{\Omega(\xi)}2^{j|P|}\psi(2^j\xi).
\]
For $j\ge1$ the cutoff is supported in a fixed annulus, so rapid
decay of $\psi$ absorbs $2^{j|P|}$ and every fixed number of factors
$2^j$ from differentiation. Thus each Schwartz seminorm of
$2^j\widehat c_j$ is bounded uniformly in $j\ge0$ by finitely many
seminorms of $\psi$. By continuity of the Fourier transform and
its inverse, increasing $d$ once for the finitely many $P$ gives
\[
 |c_j(u)|\lesssim B_\varphi 2^{-j}(1+|u|)^{-N-10}
 \lesssim B_\varphi 2^{-j}\sum_{k=1}^\infty2^{-10k}\prod_{i\in V} g_{4^k}(u_i).
\]
For the last inequality take $2^k$ comparable to $1+|u|$. We obtain
\[
 \varphi_{[T]}=\sum_{j=0}^\infty(\Psi^P)_{[t_j]}*(c_j)_{[t_j]}
 \qquad\text{absolutely in }\textup{L}^1(\R^V).
\]
Indeed the Fourier transform of the sum over $0\le j\le J$ telescopes to
$\widehat\varphi(T\xi)\chi(2^{-J}T\xi)$.

For grid inputs $|F_e|\le\one_{E_e}$ this gives
\begin{align*}
 |\mathcal T(F)(T,z)|&\lesssim B_\varphi\sum_{j=0}^\infty\sum_{k=1}^\infty
 2^{-j-10k}\int_{\R^V} R(t_j,z,u)\prod_{i\in V} g_{4^k}(u_i)\dd u,\\
 R(t,z,u)&=\left|\int_{\R^V}\mathcal F(x)
 (\Psi^P)_{[t]}(x-Lz-tu)\dd x\right|.
\end{align*}
The majorant is measurable and no coefficients $c_j$ occur in it.
Thus we need no joint measurability for the Fourier expansion. Integrate over $(0,\infty)\times\R^2$ against $\lambda$ by Tonelli,
change $T$ to $t_j$ and apply
Proposition~\ref{prop:gauss} with $\beta=4^k$, exhausting the scale
axis by finite windows. Complex inputs follow by expanding into
real and imaginary parts. Since $\sum_{k=1}^\infty2^{-10k}(1+4^k)^4<\infty$,
we conclude that
\[
 \|\mathcal T(F)\|_{\textup{L}^1(\lambda)}
 \lesssim B_\varphi n_0 H^5
 \lesssim_{\vec p} B_\varphi(n_0/n_*)^\epsilon\prod_{e\in E} n_e^{1/p_e},
 \qquad \epsilon=\tfrac12\min_{e\in E}(1/p_e).
\]
The last step uses $\prod_{e\in E} n_e^{1/p_e}\ge n_0(n_*/n_0)^{2\epsilon}$.

\smallskip
\noindent\emph{Summing the levels.}
For $e\in E$ and $l\in\Z$ let $n_{e,l}$ be the area of
$\{x\in\R^2:2^l\le |F_e(x)|<2^{l+1}\}$ for arbitrary grid inputs.
For $k\in\Z$ put
\[
 A_e(k)=\sum_{\substack{l\in\Z\\2^k\le n_{e,l}<2^{k+1}}}2^l n_{e,l}^{1/p_e}.
\]
Within each group the largest $l$ dominates by geometric summation.
Hence $\sum_{k\in\Z} A_e(k)^{p_e}\lesssim\sum_{l\in\Z}2^{lp_e}n_{e,l}
\le\|F_e\|_{\textup{L}^{p_e}(\R^2)}^{p_e}$. Expanding in levels and dividing each piece
by $2^{l+1}$ to apply the preceding bound gives
\[
 \|\mathcal T(F)\|_{\textup{L}^1(\lambda)}\lesssim_{\vec p} B_\varphi
 \sum_{(k_e)\in\Z^E}2^{-\epsilon(\max_{e\in E} k_e-\min_{e\in E} k_e)}
                    \prod_{e\in E} A_e(k_e).
\]
Fix $f\in E$ and the differences $(k_e-k_f)_{e\in E\setminus\{f\}}$.
H\"older in $k_f\in\Z$ bounds the sum of products by
$\prod_{e\in E}\|A_e\|_{\ell^{p_e}(\Z)}$.
The exponential factor is summable over $\Z^{E\setminus\{f\}}$ since the
spread dominates $\max_{e\in E}|k_e-k_f|$. This proves \eqref{eq:cts} on grids.

Finally, compactly supported grid functions are dense in each
$\textup{L}^{p_e}(\R^2)$, and finitely many grids admit a common refinement.
The pointwise continuity proved above and Fatou's lemma give
\eqref{eq:cts} for all the stated inputs.
\end{proof}

\section{Sharpness for the class of graphs}\label{sec:sharp}

\begin{proposition}
If $P$ is contained in an edge, \eqref{eq:cts} can fail for a
fixed smooth compactly supported kernel. At every boundary point
of the H\"older simplex there is a graph with the prescribed
number of edges for which the strong bound fails even with
\eqref{eq:selection}.
\end{proposition}

\begin{proof}
Suppose $P\subseteq f$. Take a smooth real compactly supported
bump $\phi$ of integral one on $\R$ and use $\phi'$ at the selected
vertices and $\phi$ elsewhere. Cut all inputs to a fixed square
large enough to have no effect when $|z|\le1$ and $0<T<1$.
For $P=\emptyset$ use ones on the square, giving divergence at zero.
Otherwise use ones except on $f$, where we take
\[
        \sum_{j=1}^n\varepsilon_j
             \exp\left(2\pi\mathrm i R^j\sum_{i\in P}x_i\right)
\]
with independent random signs. The expected norm is $O(\sqrt n)$,
by expanding an even moment above $p_f$ (only terms with paired
indices survive). But the expected absolute local form dominates
the modulus $|\widehat{\phi'}(TR^j)|^{|P|}$ of each summand,
since $\tfrac12(|x+y|+|x-y|)\ge|y|$ when averaging its sign. This is bounded below on $TR^j\in J$
for a fixed nondegenerate interval $J\subset(0,\infty)$. Large
fixed $R$ gives $n$ disjoint scale intervals of equal logarithmic
length in $(0,1)$, a contradiction.

At a boundary point some exponent is infinite. For at least three
edges take a triangle $a,b,c$ with centers $(z_1,z_2,-z_1-z_2)$,
adding leaves at $a$ with center $z_2$ as needed. Select the triangle,
use $\Psi^P$, and assign the infinite exponent to $bc$. Set
\[
 F_{bc}=\operatorname{sgn}(b+c),\qquad
 F_{aj}=\one_{[0,\epsilon]}(a)\one_{[-4,4]}(x_j)
             \quad(j\sim a).
\]
The product of norms is $8\epsilon$. For $4\epsilon<T<T_0$,
$T\le z_1\le 2T$, $|z_2|\le1$, integration over $a\in[0,\epsilon]$ gives magnitude
$\gtrsim\epsilon/T$ since the argument of $g'_1$ lies in $[-2,-3/4]$.
Without the cutoffs, integration over $(b,c)\in\R^2$ gives
$\int_{\R}g_2''(s)\operatorname{sgn}(s-z_1/T)\dd s=-2g_2'(z_1/T)$,
bounded away from zero in modulus. The cutoffs cost uniformly
little by Gaussian decay for small fixed $T_0$, and each leaf
contributes a factor bounded below. The center region has area $2T$,
so the left side is $\gtrsim\epsilon\log(1/\epsilon)$.

For two edges take $ab,ac$ with exponents $1,\infty$, centers
$(z_1,z_2,z_2)$, and selected leaves $b,c$. Use $\Psi^P$ with
$F_{ab}=\one_{[-4,4]}(a)\one_{[0,\epsilon]}(b)$,
$F_{ac}=\operatorname{sgn}(c)$. Interchange $z_1,z_2$ in the
preceding region. The integrals over $b\in[0,\epsilon]$ and $c\in\R$ have magnitudes
$\gtrsim\epsilon/T$ and $2g_1(z_2/T)$, giving the same contradiction.
\end{proof}

\section*{Lean formalization}
Lean 4 formal verification of Theorem \ref{th:continuous} is available on GitHub \cite{github} and deposited in Palomar \cite{Palomar}.

\section*{AI usage}
ChatGPT-6.3 Astra orchestrated by Vjekoslav Kova\v{c} discovered
the proof formalized in Lean. OpenAI GPT-6 (Codex) wrote the Lean code and prepared this shorter exposition based on the Lean proof. 

The uploader claims no credit for the mathematical ideas beyond the published literature. The present draft is almost entirely AI generated and is meant to serve as raw material that will be studied in future collaborations.

\end{document}